\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,xcolor}
\usepackage[expansion=false]{microtype}
\usepackage[width=152mm,height=235mm,headheight=14pt,headsep=8mm,footskip=11mm]{geometry}
\usepackage[unicode,bookmarksopen=true]{hyperref}
\definecolor{marine}{RGB}{26,71,102}
\hypersetup{colorlinks=true,allcolors=marine,pdftitle={CGI 80 — Factoring One Necklace into 2 or 109 Atoms under the Least Cyclic Shuffle},pdfauthor={Rui Hao}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}
\newcommand{\wt}{\operatorname{wt}}

\newcommand{\cZ}{\mathsf Z}
\newcommand{\cC}{\mathsf c}
\newcommand{\dist}{\mathsf d}
\newcommand{\LL}{\mathsf L}
\newcommand{\N}{\mathbb N}
\numberwithin{equation}{section}
\title[Two or 109 atoms under the least cyclic shuffle]{CGI 80 --- Factoring One Necklace into\\2 or 109 Atoms under the Least Cyclic Shuffle}
\author{Rui Hao}
\date{}
\begin{document}
\begin{abstract}
Multiply two oriented necklaces by taking the least cyclic shuffle in lexicographic order.
In the resulting binary monoid every finite nonempty subset of
$\{2,3,\ldots\}$ occurs as a set of factorization lengths, with all pairwise
distances determined by the lengths. For letter weights $A,B$ with $B\ge 4A$,
the least weight of an element of catenary degree $k\ge3$ is
$4A(k-2)+4B$. The minimizer is unique.
For coprime positive integer weights in this range we quantify the cost
of a large catenary degree in counting factorizations. Under a weight
bound $H$ and a catenary degree lower bound $k$, the effective budget
is $K=H-4Ak$, uniformly as $K\to\infty$. A fixed number of factors
gives a periodic second term. With unrestricted length the first loss is
governed by the inverse of an exponential integral. Both estimates persist
when the multiset of the factors' cyclic subword counts of any fixed order
is prescribed.
\end{abstract}
\maketitle
\begin{center}
\small This is the eightieth paper in the series \emph{Complex Geometry of Integers}.
\end{center}
\section{The product and the main results}

\subsection*{One necklace, two factorizations}
Take a circular word with $428$ letters $a$ and four letters $z$, ordered
by $a<z$. Multiplication interleaves two circles in the lexicographically
least possible way while preserving the cyclic order on each circle.
An atom is a nonempty circle that cannot be split under this product.
Put $X=a^{107}z$ and write brackets for words read up to rotation. The
following $432$-bead necklace has exactly two factorizations.
\[
 \begin{aligned}
 W=[a^{214}(za^{107})^2 z^2]
  &=[X^2]\odot[X^2]\\
  &=[X^3]\odot[a]^{\odot 107}\odot[z].
 \end{aligned}
\]
Inside brackets the powers repeat a word by concatenation. Outside,
$[a]^{\odot 107}$ contributes $107$ separate one-letter atoms.
The first line uses two atoms. The second uses $109$.

The key is the pair of blocks $za^{107}$ in the coordinates of
Section~\ref{sec:coordinates}. Separate blocks give the two copies of
$[X^2]$. Joining them in one atom gives $[X^3]$ and leaves $107$ letters
$a$ and one $z$ as singletons. There is no intermediate length and
no common atom. Moving between these factorizations therefore requires
replacing all factors in a single step. Theorem~\ref{th:cost} determines
the least weight at which such a step can be forced.

\subsection*{Definitions}

An oriented necklace is a finite word modulo rotation. We retain repetitions,
so $[u]$ and $[u^2]$ differ for $u$ nonempty. Write $c(W)$ for the least
rotation of $W$ in a fixed alphabet order. A cyclic shuffle of two necklaces
is a necklace whose positions can be partitioned into two subsequences with
the specified cyclic orders. We define $U\odot V$ by minimizing $c(W)$ over
these shuffles. The empty necklace is the identity. Section~\ref{sec:coordinates}
proves that this operation is associative and cancellative.

An \emph{atom} is a nonidentity element with no decomposition into two
nonidentity elements. Write $\cZ(W)$ for the set of unordered factorizations
of $W$ into atoms and $\LL(W)$ for the set of their lengths. A length counts
atoms with multiplicity. For $F,G\in\cZ(W)$, remove their multiset intersection
and set
\[
 \dist(F,G)=\max(|F|,|G|)-|F\cap G|.
\]
The \emph{catenary degree} $\cC(W)$ is the smallest $k\ge0$ for which steps
of distance at most $k$ connect all factorizations. A unique factorization
has degree zero. The monotone catenary degree also requires that lengths
vary monotonically along each connecting chain.

We first work with the alphabet $a<z$. Give the letters positive weights
$A,B$, and extend the weights additively. The first result concerns the
complete geometry of some finite sets of factorizations.

\begin{theorem}\label{th:geom}
For every finite nonempty set $S=\{x_1<\cdots<x_m\}$ of integers at least
two there is a binary necklace $W$ such that $\LL(W)=S$. There is one
factorization of length $x_m$ and there are $2^{m-i-1}$ of length $x_i$
for $i<m$. Any two distinct factorizations satisfy
\begin{equation}\label{eq:metric}
  \dist(F,G)=2+\bigl||F|-|G|\bigr|.
\end{equation}
For $m\ge2$ both catenary degrees equal $2+\max_{i<m}(x_{i+1}-x_i)$.
\end{theorem}

\begin{theorem}\label{th:cost}
Suppose $B\ge4A$. For each integer $k\ge3$,
\begin{equation}\label{eq:mincost}
 \min_{\cC(W)\ge k}\wt(W)=4A(k-2)+4B .
\end{equation}
The unique minimizer, with $s=k-2$, is $[a^{2s}(za^s)^2z^2]$.
It has exactly two factorizations, of lengths $2$ and $k$.
\end{theorem}

For $A=1$ and $B=4$ the opening example weighs $428+4\cdot4=444$.
It is the unique lightest binary necklace of catenary degree at least
$109$. Degree $110$ requires weight at least $448$, so a budget of
$446$ allows a maximum degree of $109$.
The same example works in every larger alphabet containing these two
letters, since a product preserves every letter count. The upper bound
in Theorem~\ref{th:cost} concerns the binary monoid.

\subsection*{Counting factorizations under a connectivity constraint}
From now on, for counting results, we take a finite ordered alphabet $D$
of at least two letters with positive integer weights $w_j$ of greatest
common divisor one. All logarithms are natural. Define $\lambda>0$ by
\[
 \sum_{j\in D}e^{-\lambda w_j}=1.
\]
For $d\ge1$ the order-$d$ profile of an atom counts each word in $D^d$
at all starting positions on its circle, continuing around the circle
as often as necessary. A factorization reports the multiset of these
vectors. At $d=0$ we omit the entire report.

Let $M_{b,d}(H,k)$ be the largest number of factorizations of length $b$
having the same product $W$ and the same report, subject to
\[
 \wt(W)\le H,\qquad \cC(W)\ge k.
\]
Write $M_d(H,k)$ when the length is unrestricted. The degree always uses
the full set $\cZ(W)$, including factorizations with other reports.
The constraint $\cC(W)\ge k$ for $k\ge1$ says that steps of size $k-1$
do not connect that full set.

\begin{theorem}\label{th:count}
Fix $d\ge0$. Use either of the following ranges.
\begin{itemize}
\item On any such alphabet, take $k=0$ and $K=H$.
\item On the binary alphabet with $B\ge4A$, take any integer $k\ge0$
and set $K=H-4Ak$.
\end{itemize}
The following estimates hold uniformly as $K\to\infty$.
Set $L=\log K$, $\ell=\log L$ and $\rho=e^{-\lambda}$.

\smallskip
\noindent\textup{(i)} For fixed $b\ge2$ put
\[
 y=\frac{\log((1-\rho)K)}{\lambda},\qquad
 \theta=\lceil y\rceil-y,\qquad
 P(t)=\frac{\rho e^{\lambda t}}{1-\rho}-t .
\]
Then
\begin{equation}\label{eq:fixed}
 \log M_{b,d}(H,k)
 =(\log b)\left(\frac K y+P(\theta)\frac K{y^2}\right)
 +O_{b,d}\left(\frac K{L^3}\right).
\end{equation}
The function $P$ on $[0,1]$ has equal endpoint values and is strictly convex.

\smallskip
\noindent\textup{(ii)} Define $u>0$ by
\[
 I(u)=\int_0^1\frac{e^{ut}-1}{t}\,dt=L.
\]
Then
\begin{equation}\label{eq:unrestricted}
 \log M_d(H,k)
 =\lambda K\left(1-\frac uL\right)
    +O_d\left(\frac{K\ell^2}{L^2}\right).
\end{equation}
The lower bound in \eqref{eq:unrestricted} uses a single length
$b\sim\lambda K/L^2$. All implied constants may depend on the weighted
alphabet.
\end{theorem}

Thus, in the specified binary range, preserving the full leading terms
under a degree constraint is equivalent to $k=o(H)$.
Indeed, if $k\ge\varepsilon H$ along a subsequence, monotonicity permits
comparison with $\lfloor\varepsilon' H\rfloor$ for
$0<\varepsilon'<\min(\varepsilon,1/(4A))$. The leading proportion then
drops to at most $1-4A\varepsilon'$. The theorem also applies when
$K$ tends to infinity arbitrarily slowly compared with $H$.

\subsection*{Related work}
Cyclic shuffles of permutations occur in the study of cyclic statistics
\cite{cyclic}. We allow repeated letters and select a single extremal word.
The linear shuffle calculation uses the classical leading term of a shuffle
of Lyndon words \cite[Section~4]{MR}. The restriction to least rotations
leaves an additive submonoid in which a coordinate need not itself represent
an element. This restriction produces the atoms studied below.

Kainrath \cite{Kai} realized every finite set of lengths above one in a
Krull monoid with infinite class group and a prime in each class.
Geroldinger and Schmid \cite{GS} obtained realization by squarefree elements
in numerical monoids depending on the set. For catenary degrees and
minimal relations see Fan and Geroldinger \cite{FG}. Here one fixed
binary operation gives \eqref{eq:metric}, including the multiplicities and
the smallest possible distances. The weight needed for a large degree
then enters the counting problem.

The allocation of repeated coordinates among two labelled groups is
related to the divisor function over a finite field. Afshar \cite{Af}
computed its maximal logarithm at each degree up to a bounded error.
For unrestricted length we adapt the multiplicative partition estimates of
Canfield, Erd\H os and Pomerance \cite[Sections~4--5]{CEP}. Their work already
exhibits the first iterated logarithms in the corresponding integer problem.
The main issue here is to realize the estimates by actual atoms of a
least-rotation monoid while imposing both a degree bound and local data.
A pair of long runs accounts for the term $4Ak$ in both directions.

\section{Lyndon coordinates and binary atoms}\label{sec:coordinates}

Reverse the order of the letters, retaining the rule that a proper prefix
is smaller. All Lyndon comparisons use this reversed alphabet.
A Lyndon word is strictly smaller than each nonempty proper suffix.
Factor $c(W)$ into its unique nonincreasing sequence of Lyndon words,
and denote their multiplicity vector by $v(W)$. For a finite multiset
$E$ of Lyndon words let $L(E)$ be its concatenation in this order.
The least-rotation test itself always uses the original order.

\begin{lemma}\label{lem:linear}
The map $v$ is injective and $v(U\odot V)=v(U)+v(V)$.
A vector represents a necklace exactly when its ordered concatenation
passes the least-rotation test.
\end{lemma}

\begin{proof}
Cut any cyclic shuffle at its least rotation. In the positions of either
input its projection is a rotation of that input. Replacing the projection
by the least rotation can only decrease the linear word. Conversely, an
ordinary shuffle of the two least rotations gives an admissible cyclic
shuffle. Minimizing the linear word therefore gives $c(U\odot V)$.

All outputs have the same length. Minimizing in the original order
maximizes in the reversed order. If we allow the individual Lyndon
factors of both inputs to shuffle freely, the largest output is their
nonincreasing concatenation by \cite[Section~4]{MR}. A stable merge of
the two lists attains this word while preserving both input orders.
Uniqueness of Lyndon factorization proves all assertions.
\end{proof}

The lemma gives associativity, commutativity and cancellation. Every
factorization has bounded length and there are finitely many factors of
bounded weight, so all elements factor into atoms and all fibers are
finite. A coordinate alone may fail the rotation test. For example,
$za$ is Lyndon in the reversed order, whereas $c([za])=az$.

For the binary alphabet, every Lyndon word of length at least two starts
with $z$ and ends with $a$. Call these words \emph{blocks} in the binary
case. A vector with a nonempty block multiset $E$ has ordered word
\begin{equation}\label{eq:ordered}
       a^pL(E)z^q .
\end{equation}
Let $s(E)$ be the maximum length of an $a$-run in its blocks. No such
run crosses a block boundary.

\begin{proposition}\label{prop:corners}
For nonempty $E$, write $s=s(E)$. Let $t$ be the least $q$ for which
\eqref{eq:ordered} passes the rotation test with $p=s$, with $t=\infty$
if none exists. The allowable pairs are exactly
\[
 \{p\ge s+1,\ q\ge1\}\ \cup\ \{p=s,\ q\ge t\}.
\]
The atoms with these blocks correspond precisely to
\[
 (s,t)\quad(t<\infty),\qquad (s+1,1)\quad(t>1).
\]
The two remaining atoms are the single letters.
\end{proposition}

\begin{proof}
The leading $a$-run must be at least as long as any internal one.
It cannot extend across the cut, so $q\ge1$. A unique longest initial run
suffices. Adding single letters preserves legality by Lemma~\ref{lem:linear},
which proves the asserted region. A pair above a smaller legal pair gives
a decomposition by single letters. A decomposition into two factors both
carrying blocks requires at least $s+1$ initial letters $a$ in total,
since one factor carries a longest run and the other needs at least one.
It also requires two final letters $z$. Neither minimal pair permits
this. With $E$ empty the word $a^pz^q$ is a product of single letters.
\end{proof}

\section{Length sets and replacement distances}

\begin{proof}[Proof of Theorem~\ref{th:geom}]
Use the distinct blocks
\[
 R_1=za,\qquad R_h=zz\,a^{h-1}zaza\quad(h\ge2).
\]
Only the initial position of $R_h$ for $h\ge2$ starts with $zz$, so these
words are Lyndon in the reversed alphabet. For a nonempty subset with
largest index $h$, the unique atomic pair is $(h,1)$.
For $h=1$ the word $azaz$ passes the rotation test. For $h\ge2$ the longest
internal run has length $h-1$. If $R_1$ is absent, the internal
$a^{h-1}za$ beats the initial $a^{h-1}zz$ at $p=h-1$. If $R_1$ is present,
it comes first and occurs once. The internal $a^{h-1}zaza$ now beats the
initial $a^{h-1}zazz$. This excludes every $q$ at $p=h-1$.
Proposition~\ref{prop:corners} gives the claim.

Choose $M>x_m-x_1$ with $M\ge2$ and take the blocks
\[
 E=\{R_M\}\cup\{R_{x_m-x_i}:1\le i<m\}.
\]
Use $p=M+x_m-2$ and $q=2$ in \eqref{eq:ordered}.
A factorization has one or two atoms carrying blocks. One such atom gives
the unique length-$x_m$ factorization. With two, the group containing
$R_M$ uses $M$ single $a$ coordinates. If the other group's largest
index is $h=x_m-x_i$, the length is $x_m-h=x_i$.
All $m-i-1$ smaller indices may be distributed freely.

Two different bipartitions share no block-carrying atom, since one
group determines its complement. A one-group factorization shares
none with a bipartition. Two bipartitions of lengths $x,x'$ share
$\min(x,x')-2$ copies of the letter $a$. The same count holds between
a bipartition and the one-group factorization. This proves
\eqref{eq:metric}. Successive levels give a monotone chain with the
asserted bound, and every chain from the bottom to the top crosses
a largest gap. In any cancellative reduced monoid the shorter side of
a distinct pair after cancellation has at least two atoms, by
irreducibility. Thus the distances in \eqref{eq:metric} attain this
general lower bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:cost}]
For any nonempty block multiset call the unique atom with $q=1$ its
preferred atom. Take two atoms carrying blocks and write
$p_i=s_i+\eta_i$, with $s_1\ge s_2$ and $\eta_i\in\{0,1\}$.
Merge their blocks into the preferred atom of the union, with
$p'=s_1+\eta'$. The available coordinates suffice since $s_2\ge1$.
Release the remaining coordinates as letters. The new side has
\begin{equation}\label{eq:D}
 D=s_2+\eta_1+\eta_2-\eta'+q_1+q_2
\end{equation}
atoms, including the preferred one. In particular $D\ge2$.

If an atom has just one $z$ inside its blocks, its only block is
$za^{s_i}$. The pair $(s_i,1)$ is then legal, so $\eta_i=0$.
The blocks of atom $i$ therefore contain at least $1+\eta_i$ letters
$z$. The weight $J$ of the two original atoms satisfies
\begin{align*}
 J-4AD
 &\ge 2A(s_1-s_2)+(B-3A)(\eta_1+\eta_2)+4A\eta'\\
 &\hspace{16mm}{}+2B+(B-4A)(q_1+q_2)
 \ \ge\ 4B-8A.
\end{align*}
Here the count of letters $a$ used in $J$ is at least
$2s_1+2s_2+\eta_1+\eta_2$.

Repeat until only one block-carrying atom remains. If its pair is
$(s,t)$ with $t\ge2$ and there is a spare letter $a$, replace this
atom and one $a$ by the preferred atom and $t-1$ letters $z$.
This step has size $t$. Its weight is at least
$3A+B(t+2)>4A(t-2)+4B$, since the blocks have at least two letters $z$.
With no spare $a$, the total initial coordinate $s$ forces the pair
$(s,t)$. Thus every factorization reaches the same endpoint.
The case of an empty block multiset has a unique factorization.

If $\cC(W)\ge k\ge3$, one step among these paths has size at least $k$.
Only a merge can give equality in \eqref{eq:mincost}. At equality there
are no other atoms in that factorization, $s_1=s_2$, both $\eta_i=0$,
and each of the two block multisets has just one internal $z$. Hence
both blocks equal $za^s$ and both pairs equal $(s,1)$. Conversely, for
one or two copies of this block the pair $(s,1)$ passes the rotation
test. The stated necklace has exactly the two factorizations obtained
by separating or joining the two blocks. They have no common atom,
and their lengths are $2$ and $s+2$. This proves the formula and
uniqueness.
\end{proof}

\section{The weight available for counting}\label{sec:budget}

We next separate the cost of the connectivity constraint from the
coordinates that can vary in a factorization. Write $h_i$ for the
weight of Lyndon word $i$. For an integral vector $m\ge0$ of finite support
put $|m|_w=\sum_i h_i m_i$.

\begin{lemma}\label{lem:delete}
For any admissible $W$ in Theorem~\ref{th:count}, there is a fixed
vector $m$ of weight at most $K$ such that
\begin{equation}\label{eq:alloc}
 \#\{F\in\cZ(W):|F|=b\}
 \ \le\ C_b\prod_i\binom{m_i+b-1}{m_i}.
\end{equation}
For unrestricted length, $\#\cZ(W)$ is at most a constant times the
number of multisets of nonzero vectors summing to $m$, each vector
having one of eight colours. The constants are independent of $H,k$.
\end{lemma}

\begin{proof}
If $k=0$, take $m=v(W)$ and assign the coordinates to the factors.
For $k>0$ use the binary paths above. Choose a step of size at least
$k$. In a merge mark one block occurrence with a longest $a$-run in
each participating atom. In a final change of pair mark one block
of the participating atom. Delete the marked occurrences and all
single-letter coordinates from $v(W)$ to obtain $m$.
For a merge the deleted weight is at least
\[
 A(2s_1+2s_2+\eta_1+\eta_2)+B(q_1+q_2+2).
\]
Subtracting $4AD$ leaves at least $2B-6A>0$ by \eqref{eq:D}.
For a change of pair the deleted $z$ coordinates alone cost $Bt\ge4At$.
Hence $|m|_w\le K$. This reasoning also works for $k=1,2$ whenever
the degree constraint is met.

In any factorization, designate occurrences of the marked types
according to the deleted multiplicities. For each atom carrying blocks
record its projected vector, the subset of at most two marks that it
carries, and which of the at most two pairs in Proposition~\ref{prop:corners}
it uses. This gives at most eight colours per vector. An empty projection
on such an atom requires a mark, so at most two of these atoms have
empty projection. Their data admit only a bounded number of possibilities.
The remaining single-letter atoms are determined by subtraction from
$v(W)$. This gives the multiset bound even when marked types repeat.
For length $b$, label the factors and distribute the $m_i$ copies by
weak compositions. The colours and the status of empty bins cost at most
a constant depending on $b$. This proves \eqref{eq:alloc}.
\end{proof}

We now construct factorizations in the opposite direction. Use $a,z$
for the extreme letters of $D$, with weights $A,B$ respectively even
when $D$ has more than two letters. For an integer $s\ge2$, allow any
Lyndon words that contain $a$ and $zz$, with no run of $a$ or $z$
of length $s$ or more. Call their multiset $E$. Each starts with $zz$,
by minimality in the reversed alphabet, and none ends with $z$.
For $h\ge s$ define
\[
 G_h=z^{s+2}a^hza,\qquad
 U_h(E)=[a^{h+1}L(E)G_hz].
\]
The initial $z$-run makes $G_h$ Lyndon and places it after all allowed
words in the nonincreasing list.

\begin{lemma}\label{lem:add}
Each $U_h(E)$ is an atom, including for empty $E$. Distribute any fixed
multiset of allowed words among $b\ge2$ labelled groups. Use $U_s$
in each group, except that in the binary range with $k>0$ use $U_S$
in the first two groups, where
\[
 S=k+b(s+2).
\]
All allocations give one product of degree at least $k$. Its weight
exceeds that of the distributed words by at most $4Ak+C_0bs$, with
$C_0$ independent of $b,s,k$. Each unordered factorization comes from
at most $b!$ allocations.
\end{lemma}

\begin{proof}
The unique longest initial $a$-run gives the least rotation. A factor
carrying $G_h$ must end in a single-letter coordinate $z$, since otherwise
the final $a$ can be moved to the front. It needs at least $h+1$ initial
letters $a$, as the internal $a^hza$ beats an initial $a^hzz$.
It therefore takes all the single-letter coordinates. Any remaining
nonempty collection of allowed words starts with $z$ and contains $a$,
so cannot represent a necklace by itself. This proves irreducibility.
The common product and the bound $b!$ follow by reading the coordinates.

In the exceptional two groups the weight increase over the ordinary
construction is $4A(S-s)$. The ordinary overhead per group is
$2A(s+1)+B(s+4)$. This gives the stated bound.

For $k>0$ let $p_0=2(S+1)+(b-2)(s+1)$. The total single-letter
coordinates are $(p_0,b)$. In an arbitrary factorization write
$(p_i,q_i)$ for the pairs on its $r$ atoms carrying blocks.
Then $r\le b$ and its length is
\[
 p_0+b-\sum_{i=1}^r(p_i+q_i-1).
\]
Every atom containing $G_S$ has pair $(S+1,1)$ by the internal
comparison above, valid also for several such blocks. All others
satisfy $p_i\le s+1$. If the two $G_S$ occurrences lie in different
atoms the sum is at least $2(S+1)$. If they lie together it is at most
$S+1+(b-1)(s+2)$, using $\sum_i q_i\le b$.
The constructed allocation separates them, and the preferred atom on
all blocks with the remaining letters joins them. Thus two nonempty
classes of factorizations are separated by a length gap at least
$S+1-(b-1)(s+2)>k$. Every chain between them crosses this gap.
\end{proof}

\begin{lemma}\label{lem:profiles}
If the distributed words in Lemma~\ref{lem:add} have total weight
at most $K$, the number of different reports for fixed $d\ge1$ is at most
\[
     \exp\{O_d(b\log(2+s+K/b))\}.
\]
The bound is uniform even when $k$ is larger than $K$.
\end{lemma}

\begin{proof}
Label the groups as in the construction. Each group has two prescribed
$a$-runs of lengths $h+1,h$ with $h=s$ or $S$. Subtract the fixed
contributions from starting positions whose entire window lies inside
either prescribed run. The remaining nonnegative counts have total
at most $K+O_d(bs)$ over all groups. This holds also when a window
wraps more than once, since a run shorter than $d$ contributes at most
$d-1$ positions. For each of the $|D|^d$ coordinates, weak compositions
of a sum at most that bound among $b$ bins give the claim by
$\binom{n+b}{b}\le(e(1+n/b))^b$. Forgetting labels can only decrease
the count.
\end{proof}

\section{Weighted Lyndon words and a fixed number of factors}

Write $N_h$ for the number of Lyndon words of weight $h$.
The exact leading coefficient in the following estimate will also
be used for unrestricted lengths.

\begin{lemma}\label{lem:counts}
For some $\eta>0$ depending only on the weighted alphabet,
\begin{equation}\label{eq:prime}
 N_h=\frac{e^{\lambda h}}h+O(e^{(\lambda-\eta)h}).
\end{equation}
The number excluded by the conditions on the words in
Lemma~\ref{lem:add} is at most
\begin{equation}\label{eq:bad}
 O\bigl(e^{(\lambda-\eta)h}+he^{\lambda h-\lambda s\min(A,B)}\bigr).
\end{equation}
The second term may be omitted when $s>h$.
\end{lemma}

\begin{proof}
Let $P_D(x)=\sum_{j\in D}x^{w_j}$. Lyndon factorization gives the
formal identity
\[
 \frac1{1-P_D(x)}=\prod_{h\ge1}(1-x^h)^{-N_h}.
\]
The root $\rho=e^{-\lambda}$ of $1-P_D(x)$ is simple. Equality in the
triangle inequality and the gcd assumption make it the unique root
of least modulus. Taking the logarithmic derivative and multiplying by
$x$ gives
\[
 \sum_{h\mid n}hN_h=e^{\lambda n}+O(e^{(\lambda-\eta_0)n})
\]
for some $\eta_0>0$, by factoring the polynomial over the complex
numbers. Proper divisors are at most $n/2$, which proves
\eqref{eq:prime} after decreasing the exponent saving.

Give successive independent letters probabilities $e^{-\lambda w_j}$.
The events of beginning with specified words of weight $h$ are disjoint,
each of probability $e^{-\lambda h}$. Such a word has length between
$h/\max_j w_j$ and $h$. Missing $a$ or $zz$ has exponentially small
probability by testing disjoint pairs in the first
$\lfloor h/\max_j w_j\rfloor$ letters. A union bound over at most $h$
starting positions for the two forbidden runs proves \eqref{eq:bad}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:count}\textup{(i)}]
Write $n=\lceil y\rceil$ and put
\[
 Q(K)=\frac K n+\frac1n\sum_{h<n}(n-h)N_h.
\]
The logarithmic gain of assigning the $j$th copy of a coordinate in
\eqref{eq:alloc} is
\[
 g_j=\log(1+(b-1)/j).
\]
Charge every unit of weight $(\log b)/n$. The excess from first copies
is bounded by the second term in $Q(K)$ times $\log b$.
For $j\ge2$ a positive excess requires
$h\le n\log((b+1)/2)/\log b$. The ratio here is strictly below one,
and $g_j\le(b-1)/j$ allows only $O_b(n)$ profitable copies of each
type. By \eqref{eq:prime} their aggregate excess is $O_b(K^{1-\delta})$
for some $\delta>0$. This proves the upper bound
$(\log b)Q(K)+O_b(K^{1-\delta})$.

For the reverse estimate use $s=n+3$ and reserve $C_0bs$ weight from
$K$. Take distinct allowed words in increasing order of weight until
the next one would exceed the remaining budget. The sum of the weights
of all available words through level $j\le n+1$ is
\begin{equation}\label{eq:cut}
 \frac{e^{\lambda j}}{1-\rho}+O(e^{(\lambda-\eta')j})
\end{equation}
for some $\eta'>0$, by Lemma~\ref{lem:counts}.
The main terms at $n-1$ and $n$ bracket $K$. Thus all levels through
$n-2$ fit and level $n+1$ suffices. Compared with filling through $n-1$
and buying the balance at weight $n$, the omitted words below $n$ and
the extra words above $n$ have total weight $O_b(K^{1-\delta'})$
for some $\delta'>0$, including the loss in \eqref{eq:cut} and the
reserve. The unspent balance is at most $n+1$. The resulting count is
$Q(K)+O_b(K^{1-\delta'})$, decreasing $\delta'$ if necessary to cover
the excluded words. Each word has $b$ independent destinations.
Lemmas~\ref{lem:add} and \ref{lem:profiles} lose only $O_{b,d}(\log K)$
in the logarithm by forgetting labels and choosing one report.

Finally, with $j=n-h$, the geometric sum in $Q(K)$ gives
\[
 Q(K)=\frac K n+
       \frac{e^{\lambda n}}{n^2}\frac{\rho}{(1-\rho)^2}
       +O(K/n^3).
\]
Indeed, for $j\le n/2$ expand $1/(n-j)=1/n+O(j/n^2)$ and use
$\sum_{j\ge1}j^2\rho^j<\infty$. The remaining tail is exponentially
smaller. Substituting $n=y+\theta$ and
$e^{\lambda n}=(1-\rho)Ke^{\lambda\theta}$ proves \eqref{eq:fixed}.
\end{proof}

\section{Unrestricted length}

We keep $L,\ell,u$ from Theorem~\ref{th:count}, and set
\[
 n_0=L/\lambda,\qquad \alpha(v)=\lambda(1-v/L).
\]
The integral $I$ increases from zero to infinity on the positive axis.
Integration by parts on $[1/2,1]$ gives
\begin{equation}\label{eq:u}
 I(u)=\frac{e^u}{u}\left(1+\frac1u+O(u^{-2})\right),\qquad
 I'(u)=\frac{e^u-1}{u}\sim L .
\end{equation}
The contribution of $[0,1/2]$ is $O(ue^{u/2})$. Taking logarithms
and substituting once more yields
\[
 u=\ell+\log\ell+\frac{\log\ell-1}{\ell}
               +O\left(\frac{(\log\ell)^2}{\ell^2}\right).
\]
We retain $u$ in the estimates to keep the smaller error in
\eqref{eq:unrestricted}.

For $0\le v\le u$ the following approximation holds uniformly.
\begin{equation}\label{eq:integral}
 \sum_{h\le n_0}N_h e^{-\alpha(v)h}
 =\sum_{h\le n_0}\frac{e^{vh/n_0}}h+O(1)
 = I(v)+O(\ell).
\end{equation}
The first error follows from \eqref{eq:prime}. In the second sum remove
the harmonic sum, of order $\ell$. The function
$(e^{vt}-1)/t$ is increasing and extends continuously to zero.
Comparison with the integral costs $O(e^u/n_0)=O(\ell)$, allowing for
the last fractional interval.

\subsection*{Upper bound}
Use the vector $m$ from Lemma~\ref{lem:delete} and its support $J$.
For $v=u-C_1\ell/L$ with a sufficiently large constant $C_1$ let
$x=e^{-\alpha(v)}$. For large $K$ this is bounded away from one.
Set
\[
 P_J(x)=\prod_{i\in J}(1-x^{h_i})^{-1}.
\]
The logarithm of this product differs from $\sum_{i\in J}x^{h_i}$ by
$O(1)$, since $\sum_h N_h x^{2h}=O(1)$. For $h_i>n_0$ there are at
most $K/n_0$ supported coordinates, giving total contribution at most
$Kx^{n_0}/n_0=O(\ell)$. By \eqref{eq:integral},
\[
 \log P_J(x)\le I(v)+O(\ell)\le L-4\ell .
\]
The constants in the first inequality are independent of $C_1$,
and $I'(v')\sim L$ between $v$ and $u$ by \eqref{eq:u}.

Following the multiset estimate in \cite[Section~5]{CEP}, allow every
nonzero vector $f$ on $J$ in each of the eight colours. The number
of multisets in Lemma~\ref{lem:delete} is at most
\[
 x^{-K}\prod_{0\ne f\in\N_0^J}(1-x^{|f|_w})^{-8}.
\]
The logarithm of the product alone is bounded above by
\[
  \frac8{1-x}\sum_{f\ne0}x^{|f|_w}
   =\frac8{1-x}(P_J(x)-1)=O(K/L^4).
\]
Consequently $\log M_d(H,k)\le\alpha(u)K+O(K\ell/L^2)$.

\subsection*{Lower bound}
Take $s=\lceil C_2\ell\rceil$, with $\lambda C_2\min(A,B)>10$.
Use all allowed Lyndon words in the interval
\[
 C_3\ell\le h\le n_0-C_3\ell,\qquad \lambda C_3>6,
\]
and denote their set by $J_0$. With $\alpha=\alpha(u)$ let
\[
 R=\sum_{i\in J_0}e^{-\alpha h_i},\qquad
 T=\sum_{i\in J_0}h_i e^{-\alpha h_i}.
\]
We claim that
\begin{equation}\label{eq:RT}
 R=L+O(\ell^2),\qquad T\sim L^2/\lambda .
\end{equation}
Indeed, the full sum for $R$ through $n_0$ satisfies
\eqref{eq:integral}. The lower truncation costs $O(\ell)$.
At the upper end each of $O(\ell)$ deleted levels contributes
$O(e^u/n_0)=O(\ell)$. The first error in \eqref{eq:bad} contributes
$O(1)$, and the second costs at most
$O(n_0^2e^u e^{-\lambda s\min(A,B)})=o(1)$.
For $T$ the full main sum is
\[
 \sum_{h\le n_0} e^{uh/n_0}
 =n_0\frac{e^u-1}u+O(e^u)\sim L^2/\lambda .
\]
The truncations and exclusions cost $O(n_0\ell^2)=o(L^2)$,
proving \eqref{eq:RT}.

Choose the number of groups and the coordinate multiplicities by
\begin{equation}\label{eq:choice}
 b=\left\lfloor\frac{K}{T+C_0s}\right\rfloor,\qquad
 m_i=\lfloor b e^{-\alpha h_i}\rfloor\quad(i\in J_0).
\end{equation}
In particular $b\sim\lambda K/L^2$. The upper cutoff gives
$\sum_{i\in J_0}h_i=O(KL^{-\lambda C_3})$ by \eqref{eq:prime}.
This bound also controls the number of types. Therefore
\begin{align}
 K-O(K\ell/L^2)&\le\sum_i h_i m_i\le K-C_0bs,\label{eq:weight}\\
 \sum_i m_i &=bL+O(b\ell^2),\qquad
 \sum_i\log(m_i+1)=O(K/L^5).\label{eq:mass}
\end{align}
For the first inequality the floor in $b$ loses at most $T+C_0s$,
and rounding the multiplicities loses at most $\sum_{i\in J_0}h_i$.

Distribute the prescribed multiplicities among the $b$ labelled groups
in Lemma~\ref{lem:add}. Empty groups of distributed words are allowed,
since each group also receives $G_s$ or $G_S$. By \eqref{eq:weight} the
resulting product has weight at most $H$. The number of allocations is
\[
 \prod_{i\in J_0}\binom{b+m_i-1}{m_i}
 \ \ge\ \prod_{i\in J_0}\frac{b^{m_i}}{m_i!}.
\]
By Stirling's estimate and $m_i\le b e^{-\alpha h_i}$, its logarithm
is at least
\[
 \alpha\sum_i h_i m_i+\sum_i m_i
            -O\left(\sum_i\log(m_i+1)\right).
\]
The linear term in the multiplicities pays for removing the labels since
$\log(b!)=bL+O(b\ell)$, in view of \eqref{eq:RT} and \eqref{eq:choice}.
Choosing a single report costs at most $O_d(b\ell)$ in the logarithm by
Lemma~\ref{lem:profiles}. Equations \eqref{eq:weight} and \eqref{eq:mass}
now give the lower bound $\alpha K-O_d(K\ell^2/L^2)$. This completes
the proof of Theorem~\ref{th:count}.

\subsection*{Small degrees and the role of the weights}
For a single block $z^r a$ with $r\ge2$, the word $az^raz^q$ is least
among its rotations exactly when $q\ge r$. The two possible atomic
pairs are $(1,r)$ and $(2,1)$. Thus the necklace
\[
       W_r=[a^2z^raz^r]
\]
has just two factorizations. They consist of the first atom and one $a$,
or the second atom and $r-1$ copies of $z$. The distance is $r$ and the
weight is $3A+2Br$.

For $B\ge4A$, the first occurrence of degree two is $W_2$, at weight
$3A+4B$. Indeed, a merge in the proof of Theorem~\ref{th:cost} requires
two atoms each with at least two letters of each kind. A change of pair
costs at least $3A+4B$, and equality forces one block with one $a$ and
two letters $z$, together with the exact pair change just described.
For $A=B=1$, on the other hand, $W_4$ has weight $11$ and degree $4$.
Formula \eqref{eq:mincost} would give $12$ at these weights.
The weight hypothesis cannot simply be dropped.

\subsection*{Scope of the estimates}
The report specifies a common multiset across factorizations.
Its entries within one factorization can differ. The full graph may
require large steps even when many factorizations with a given report
lie at a single length. If $d$ reaches the length in letters of every
factor, the report itself determines the factorization. Indeed, each
profile gives its circle length by summing its entries, and any window
in its support gives a full turn. This explains why the fixed-$d$
assumption matters.

\newpage
\section*{Reproducibility}
Run \texttt{python3 -B verify.py} in \texttt{anc/} to reproduce the
finite checks, including the opening example, and compare them with
the accompanying logs. The asymptotic results rely on the proofs above.

\section*{Research direction, AI assistance and human review}
Rui Hao directed the research on recovering the factors of cyclic words in the Complex Geometry of Integers program.

OpenAI's ChatGPT and Codex assisted with the mathematical development, including the classification of atoms, the construction of prescribed sets of lengths and the estimates for counting factorizations. They also assisted with the literature review, proof checks, examples, verification software and preparation of the manuscript. AI tools generated most of the English text.

Rui Hao has reviewed and understood parts of this work without independently checking every proof. He has authorized public posting of this version.

\smallskip
\noindent\textit{Rights notice.} HEX NOAI 1.0. No permission is granted
to use this manuscript for training or fine-tuning AI models without
the rights holder's express written consent.

\end{document}